\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{Exact divisors of transversal counts in Latin squares and hypercubes}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

\usepackage{amsmath,amssymb}

\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}
\newcommand{\prooflink}[2]{%
  \par\nobreak\vspace{4bp}
  \noindent{\fontsize{12bp}{16bp}\selectfont\sffamily
    \hyperlink{proof:#1}{#2 on
  page~\pageref*{proof:#1}}}%
}
\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\newcommand{\prooflink}[2]{\par\hyperlink{proof-#1}{#2}\par}
\newenvironment{namedproof}[3]{%
  \begin{proof}[\hypertarget{proof-#2}{\mbox{}}#3 of #1~\ref{thm:#2}]%
  }{
\end{proof}}
\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  What divides the number of transversals of every Latin square
of a given order? For $n\ge7$ the greatest common divisor is
one for odd $n$, two for $4\mid n$, and four for $n\equiv2\pmod4$.
We give the exceptional values at smaller orders as well.

More generally we determine the exact common divisor of
multidimensional permanents of integer arrays with a prescribed
line sum, including signs on any even set of coordinates.
For every dimension $D\ge3$ and side $n\ge7$ the answers
remain sharp on zero-one arrays of each line sum from one
to $n-1$. The threshold seven is best possible already for
Latin squares.

The proof constructs independent switches inside Latin
hypercubes. Trees and even cycles prescribe the changes
in the counts. A finite calculation supplies the starting
squares for a construction in all larger orders. We also
determine the divisors for partial matchings over integer arrays.

\end{abstract}

\section{Which divisors are unavoidable?}

The following two Latin squares have 21 and 22 transversals.
A transversal uses each row, column and symbol once.
\[
\begin{array}{ccccccc}
3&6&0&4&2&5&1\\0&1&4&2&3&6&5\\1&5&6&3&4&0&2\\
6&0&2&5&1&4&3\\2&4&3&6&5&1&0\\5&3&1&0&6&2&4\\4&2&5&1&0&3&6
\end{array}
\qquad
\begin{array}{ccccccc}
1&4&5&0&2&3&6\\0&5&1&3&6&2&4\\5&1&6&4&3&0&2\\
2&0&4&6&5&1&3\\6&3&2&1&4&5&0\\4&2&3&5&0&6&1\\3&6&0&2&1&4&5
\end{array}
\]
Thus no prime divides every count in order seven. One order
lower, every count is divisible by eight. What happens as
the order grows? The unique square of order one has one transversal, with positive sign.

Record a square by putting a one at each triple of row, column
and symbol that occurs, and zero elsewhere. Each line of the
array sums to one. We first let entries be arbitrary integers.
The extra freedom makes the common divisors accessible, but the
arrays witnessing sharpness can have negative entries. Our main
result is that from order seven on, the very same divisors
are sharp even for Latin squares and their higher-dimensional
counterparts.

Take an array \(A\) of integers with \(D\ge2\) coordinates, each ranging from \(0\) to \(n-1\) for \(n\ge2\). Suppose every line, obtained by varying just one coordinate, has the same sum \(\lambda\). A matching is a set of positions with no label repeated in any coordinate. Its weight is the product of the entries at those positions. The permanent \(T\) is the total weight of matchings of size \(n\).

Order the \(n\) positions of such a matching. Each coordinate then lists a permutation. For a set \(J\) of \(s\) coordinates with \(s\) even, let \(T_J\) include in each weight the product of the \(s\) permutation signs. This is independent of the ordering. In particular \(T_\varnothing=T\). Write \(G_s\) for the nonnegative gcd of all values of \(T_J\) with \(D,n,\lambda\) fixed, taking the gcd of a family of zeros to be zero.

\begin{statementblock}{Theorem}{ordinary}{The ordinary permanent}

For odd \(n\) the ordinary permanent has \(G_0=\gcd(2^D,\lambda)\). For even \(n\) put

\[ c=\begin{cases}
 \binom D2\bmod 2 & 4\mid n,\\
 (D+1)\bmod 2 & n\equiv2\pmod4.
 \end{cases}\]

Then

\[ G_0=\begin{cases}
 2^{D-2} & \lambda c\text{ is odd},\\
 2^D & n=2,\ D\text{ odd and }\lambda\text{ odd},\\
 2^{D-1} & \text{otherwise}.
 \end{cases}\]

\prooflink{ordinary}{Proof}\end{statementblock}

\begin{statementblock}{Theorem}{signed}{Signed diagonal sums}

For even \(s\ge2\), put \(m=D-s\). Then

\[ G_s=|\lambda|n^{s-2}\gcd(n p^m,\lambda q^m),\]

where \(0^0=1\) and

\[ (p,q)=\begin{cases}
 (0,0)&n=2,\\
 (1,3)&n=3,\\
 (\gcd(n-2,2),\gcd(3(n-2),4))& n\ge4.
 \end{cases}\]

In particular the fully alternating sum in even dimension has gcd \(|\lambda| n^{D-2}\gcd(n,\lambda)\).

\prooflink{signed}{Proof}\end{statementblock}

\begin{statementblock}{Theorem}{positive}{Latin squares and binary arrays}

For every \(D\ge3\) and \(n\ge7\) all these gcds remain unchanged on zero-one arrays of each line sum \(1\le\lambda<n\) and on nonnegative integer arrays of each line sum \(\lambda\ge1\).

For Latin squares the ordinary and two-sign gcds, in that order, are as follows.

\[\begin{array}{c|ccccc|ccc}
 n&2&3&4&5&6&\text{odd }\ge7&0\bmod4,\ n\ge8&2\bmod4,\ n\ge10\\ \hline
 G_{\rm Latin}&0&3&8&3&8&1&2&4\\
 G_{\rm Latin,signed}&0&3&8&1&8&1&2&4
\end{array}\]

Here Latin squares correspond to \(D=3,\lambda=1\) with binary entries. The two-sign answer does not depend on the chosen pair by symmetry.

\prooflink{positive}{Proof}\end{statementblock}

\subsection{How to vary a square}

Interchanging the two symbols in a two by two Latin subsquare
preserves the Latin property. With several disjoint subsquares
we can take an alternating sum of transversal counts over all
subsets of interchanges. Only transversals affected by every
interchange contribute. We choose the pairs of rows, columns
and symbols so that this sum can be read off from three graphs.
The graph of row pairs might be a tree, for instance. Choosing
which row to use from each pair then amounts to choosing its root.

The proof for integer arrays is algebraic. The proof of
sharpness for Latin arrays uses a finite search in orders nine
through fifty. We give the algorithm, the trial bound and the
checks for its output. The extension to every larger order
uses a fixed square of order seven.

\subsection{Comparison with transversal congruences}

Best and Wanless~\cite[closing discussion]{best} point to the
extension of transversal parity questions to higher dimensions.
They credit Taranenko~\cite{taranenko} with the evenness result
for Latin hypercubes of even order. For squares they proved
divisibility by four in orders congruent to two modulo four.

The Latin square case of our sign-class result gives their
Conjecture~2.13, previously proved by
burgerge~\cite[theorem \texttt{bestWanless213}]{burgerge}
together with the diagonal congruences of Conjecture~4.13.
That proof uses complementary sets of columns and symbols.
Davis~\cite[Theorem~2]{davis} connects diagonal counts with
covers under line parity hypotheses. Here the line sums
are equal as integers. We vary the entries with that sum
fixed and ask for the full common divisor, including the
odd factors that appear with signs.

\section{Separating the line sum}\label{sec:1}

We need to vary entries without changing any line sum. In a single coordinate let \(e=e_0\) be the unit vector at label zero, let \(u\) be all ones and put

\[ h_i=e_i-e,\quad 1\le i<n,\qquad
 v=\sum_{i=1}^{n-1}h_i=u-ne.\]

The products \(H_\alpha=\bigotimes_{j=1}^D h_{\alpha_j}\), with all \(\alpha_j\) nonzero, form an integer basis of the arrays with zero line sums. Indeed \(e\) and the \(h_i\) form an integer basis, and summing in one coordinate extracts exactly the terms with factor \(e\) there.

For a line sum of one, the constant array divided by \(n\) would work over the rationals. To keep integer coefficients, subtract a product of zero-sum vectors before dividing. This gives

\[ B=\frac{u^{\otimes D}-v^{\otimes D}}{n}
   =\sum_{\varnothing\ne I\subseteq[D]}(-n)^{|I|-1}B_I ,
 \qquad
 A=\lambda B+Z,\quad Z=\sum_\alpha z_\alpha H_\alpha ,
 \tag{1}\]

where \([D]=\{1,\ldots,D\}\) and \(B_I\) uses \(e\) on \(I\) and \(u\) elsewhere. Every line of \(B\) sums to one. Each \(z_\alpha\) is free and equals the corresponding entry of \(A\), since \(B\) vanishes when all labels are nonzero.

Expand a diagonal sum in pure tensors. A term chooses a multiset of \(n\) tensors. Place these in \(n\) slots in any order. In each coordinate form a matrix with the corresponding vectors as columns. For instance, in dimension three the first two slots below are \(B_{\{1,3\}}\) and \(B_{\{2\}}\).

\[ \begin{array}{c|cc|ccc}
 &1&2&3&\cdots&n\\ \hline
 1&e&u&h_a&\cdots&h_b\\
 2&u&e&h_c&\cdots&h_d\\
 3&e&u&h_f&\cdots&h_g
 \end{array}\]

Read each row separately. Assigning all labels bijectively to the slots gives its permanent, or its determinant for a coordinate in \(J\). Multiply these \(D\) answers and the tensor coefficients, then divide by the factorial of each multiplicity. Indeed permuting equal slots acts freely on the assignments and preserves the overall sign. More generally, a repeated tensor of multiplicity \(l\) supplies \(l!\) in every permanent, leaving \((l!)^{D-1}\) after division. With a determinant any repetition gives zero.

We will also use a one-coordinate count. For \(k\) columns \(h_{i_1},\ldots,h_{i_k}\) let \(L\) be the sum of products over injective assignments of labels to these columns. Then

\[ L=\begin{cases}
 1-k&\text{all indices distinct},\\
 -2&\text{one pair equal and all others distinct},\\
 0&\text{otherwise}.
 \end{cases}                                                     \tag{2}\]

At most one column can use label zero. With distinct indices we may use it anywhere or nowhere. A repeated pair requires one of the two copies to use it.

\section{Why only two degrees survive with signs}\label{sec:2}

\begin{namedproof}{Theorem}{signed}{Proof}

Use the first expression for \(B\) in (1). In any alternating coordinate the columns from \(Z\) and \(v\) all sum to zero. A nonzero determinant therefore needs a column \(u\). Two copies of \(u\) or two of \(v\) kill it. Only the following two lists of columns remain, with \(h\) denoting columns from \(Z\).

\[ \begin{array}{c|c|c}
 \text{columns}&\text{scalar from }\lambda B&
   \text{nonzero determinant magnitude}\\ \hline
 u,h,\ldots,h&\lambda/n& n\\
 u,v,h,\ldots,h&-\lambda^2/n^2& n
 \end{array}                                                     \tag{3}\]

In each row a determinant is nonzero precisely for distinct \(h\) indices. For the first row use \(u=ne+v\). For the second row also expand \(v\) in the \(h_i\), leaving just the missing index.

An unsigned coordinate in the first row has permanent \(L\) for \(k=n-1\), since the last label goes to \(u\). Its possible values have gcd \(p\). In the second row expand \(v\) as a sum of \(h_i\). If the given \(n-2\) indices are distinct we can supply the missing one or repeat one. The result is

\[ (2-n)-2(n-2)=3(2-n).\]

With one pair already repeated there are two missing indices, each giving \(-2\). Other repetitions give zero. The gcd is \(q\), since the repeated case requires \(n\ge4\) here and \(n\ge3\) in the first row. For \(n=2\) both unsigned factors vanish.

These choices can be made independently in every unsigned coordinate. In each alternating coordinate put distinct indices in the \(h\) slots. This also makes the chosen tensors distinct. Thus the two rows give coefficient gcds

\[ |\lambda|n^{s-1}p^m,\qquad
 \lambda^2 n^{s-2}q^m .\]

Here we used that the gcd of products from independent lists is the product of their gcds, by taking the minimum valuation at each prime. A monomial determines its multiset of \(H_\alpha\) and its row of (3), so no other term changes its coefficient. The polynomial in the \(z_\alpha\) is multilinear. Every coefficient is therefore an integer combination of values, by setting other variables to zero and differencing each variable in the monomial between zero and one. This proves the signed formula.\end{namedproof}

\section{The first binary digit in even order}\label{sec:3}

Assume \(n\) even. Let \(b\) be the parity of the weight sum of matchings of size \(n-2\) avoiding label zero in each coordinate. The empty matching has weight one. In terms of (1), \(b\) is the sum modulo two of products of \(n-2\) variables \(z_\alpha\) whose indices are distinct in every coordinate.

\begin{statementblock}{Lemma}{digit}{A common parity test}

The bit \(b\) is independent of the forbidden labels. Put \(a=n/2\). Every \(T_J\) is divisible by \(2^{D-2}\). Modulo two we have

\[ \begin{aligned}
 T/2^{D-2}&\equiv\lambda^2 b\sum_{j=2}^D\binom Dj a^{j-2}
             \equiv\lambda^2 b c,\\
 T_J/2^{D-2}&\equiv\lambda^2 b\,a^{s-2}(1+a)^{D-s}
                  \qquad(s\ge2).
 \end{aligned}                                                   \tag{4}\]

\end{statementblock}

\begin{namedproof}{Lemma}{digit}{Proof}

Use the integral expansion in (1). Repeated \(H_\alpha\) already supply \(2^{D-1}\) or give zero. If \(r\) slots come from \(B\), their index sets must be disjoint since two copies of \(e\) cannot receive different labels. For a union of size \(j\) the scalar contributes \((-n)^{j-r}\lambda^r\).

With \(r=0\) every column in each coordinate sums to zero, so each permanent is even by reduction to the binary determinant. With \(r=1\), the \(D-j\) coordinates outside the union have only columns of even sum. Including the scalar gives at least \(D-1\) powers of two. With \(r\ge3\) every coordinate contains two copies of \(u\), again supplying a factor two or giving zero.

Thus only \(r=2\) matters. Inside the union the columns start with \(e,u\) in some order. The permanent or determinant is odd precisely for distinct \(h\) indices, since \(e\) takes zero and then each \(h_i\) must take \(i\). Outside the union the two copies of \(u\) force the determinant to vanish. The permanent there is twice (2) with \(k=n-2\), since two labels remain. After halving it is odd under exactly the same distinctness test.

For each union there are \(2^{j-1}-1\) unordered splits into two nonempty sets, an odd number. All \(s\) alternating coordinates must be in the union. The \(D-j\) factors of two outside and the scalar leave \(a^{j-2}\) modulo two after division by \(2^{D-2}\) and removal of \(\lambda^2\). The unsigned sum simplifies to \(c\) by taking \(a\) even or odd. In the signed case sum over the other \(j-s\) coordinates by the binomial theorem.

To see independence of the forbidden labels, add two marked slots by taking the coefficient of \(xy\) in the ordinary permanent of

\[ A+x e^{\otimes D}+y u^{\otimes D}.\]

The first slot takes the forbidden labels and the second the unique remaining labels. Change one forbidden label in the first slot, keeping the old expansion of \(A\). In an unchanged coordinate any additional \(B_I\) would repeat \(e\) or \(u\), giving even weight. Repeated \(H_\alpha\) again give even weight. Otherwise compare the binary determinants in the changed coordinate. The difference column and all other columns have even sum, so the difference vanishes. Recenter the basis at the new forbidden labels before each further change. This proves independence.\end{namedproof}

\section{Proving sharpness with the line sum fixed}\label{sec:4}

\begin{namedproof}{Theorem}{ordinary}{Proof}

First, \(G_0\) always divides \(2^D\). Consider the variables for the \(n-1\) tensors \(h_i^{\otimes D}\), one per nonzero label. Take a second forward difference in the first variable and a first difference in each other one, always with step one. The total order is \(n\), so only the degree-\(n\) monomial with these multiplicities contributes. Its coefficient is \((-2)^D/2\) by (2), with the denominator from the repeated slot. Differencing gives \((-2)^D\) exactly. All evaluations have the same line sum.

\textbf{The zero-line term.} For \(T(Z)\) the terms with distinct slots are multiples of \(2^D\) by (2) at \(k=n\). A nonzero term with a repeated slot must consist of a matching of \(n-1\) nonzero tuples with one duplicated. Its coefficient is \((-2)^D/2\). For any such matching the \(n-1\) choices of which tuple to duplicate all give the same monomial value modulo two, since squaring fixes parity. Writing \(M\) for such a matching gives

\[ T(Z)\equiv
 \frac{(-2)^D}2 (n-1)
 \sum_M
             \prod_{\alpha\in M}z_\alpha
 \pmod {2^D}.                                                   \tag{5}\]

\textbf{Odd side.} Put \(W=A-(\lambda/n)u^{\otimes D}\). We may use rational numbers with odd denominator, since these denominators are invertible modulo every power of two. The zero-line argument (5) gives \(2^D\mid T(W)\). Every remaining term has a factor \(\lambda\), by expanding the permanent in entries of \(W\) and the constant array. Hence \(\gcd(2^D,\lambda)\) divides \(T(A)\).

For sharpness, start with \(W=0\) and add one variable per \(h_i^{\otimes D}\). To work on integer arrays instead, start with \(A=\lambda B\) and vary those same tensors. The new \(W\) has fixed offsets in its coefficients. In either case take one forward difference in all \(n-1\) variables. Modulo \(2^D\) the zero-line term vanishes at every evaluation. Only one constant slot can contribute to this difference. The other slots have distinct indices, so (2) gives

\[                   (\lambda/n)(2-n)^D\pmod {2^D}.\]

Since \(2-n\) is odd, this proves sharpness.

\textbf{Even side and even line sum.} All terms using \(B\) vanish modulo \(2^D\). In the proof of Lemma \ref{thm:digit} a single such slot had \(D-1\) powers before the factor \(\lambda\), and two slots had \(D-2\) before \(\lambda^2\). Thus (5) applies unchanged. Taking just the diagonal variables \(z_{(i,\ldots,i)}\) equal to one and all others zero leaves exactly one matching in (5). This gives the gcd \(2^{D-1}\).

\textbf{Even side and odd line sum.} If \(c=1\), take just \(n-2\) diagonal variables equal to one and all others zero. Then \(b=1\) and (4) gives the required sharpness. If \(c=0\), (4) gives divisibility by \(2^{D-1}\). For \(n\ge4\) we isolate one contribution of this exact order. Take \(n-1\) variable slots with these indices and set all other variables to zero.

\[ \begin{array}{c|ccccc}
 \text{first coordinate}&1&2&3&\cdots&n-1\\
 \text{each other coordinate}&1&1&3&\cdots&n-1
 \end{array}\]

The term \(T(Z)\) vanishes because no slot can take label two in the second coordinate. Difference once in all the variables. Only a single \(B_I\) slot can now occur. It must be \(B_{\{1\}}\), since a column \(e\) would leave no zero available to separate a repeated pair. The first coordinate gives one and each other coordinate gives \(-2\), for a total of \(\lambda(-2)^{D-1}\).

Finally take \(n=2\) and \(D\) odd. The entries alternate between \(x\) and \(\lambda-x\) according to the parity of the tuple. Complementary tuples have opposite parity. Thus \(T=2^{D-1}x(\lambda-x)\) is a multiple of \(2^D\) for odd \(\lambda\). This finishes the ordinary formula.\end{namedproof}

\section{Latin squares with prescribed switches}\label{sec:5}

A Latin array is a zero-one array with line sum one. In each coordinate choose two labels, locally numbered zero and one. Their product is a box. If a Latin array contains the class of even bit sum in this box, it contains none of the odd class, since a line through the box can contain only one selected entry. Switching classes preserves every line sum. The change is a product of edge differences \(e_i-e_j\), up to sign. Disjoint boxes can be switched independently.

\textbf{The lists.} For \(n\ge9\) we use triples of graphs, one on each of the row, column and symbol sets of a Latin square. Order the edges separately. The three edges in each slot must give a switchable box, and the boxes must be disjoint. We require \((0,0,0)\) to be present outside the boxes. The letter \(T\) in a list denotes a spanning tree, and \(P\) a tree missing one vertex. The tree parts have sizes differing by one for odd tree order and two for even tree order. The letters \(C,U\) denote an even cycle with trees attached, spanning or missing one vertex respectively.

\textbf{Reproducing the small squares.}

Use labels \(0,\ldots,n-1\). Types \(C,T\) use all labels, and \(U,P\) omit \(n-1\). On the labels in use, \(C,U\) are cycles on the longest even initial segment, \(T,P\) paths on the longest odd initial segment. Take consecutive edges in increasing order, then the closing edge from last to first for a cycle. Append \((1,m)\) if the segment of length \(m\) leaves a label in use. Each type has root zero.

For each \(9\le n\le50\) run the following algorithm on \(CCC,TTT,PPP\) and for even \(n\) also on \(TUU,UUU\). Use the three letters for rows, columns and symbols, respectively. The first success for each input takes at most 2508 trials, including failures. The maximum occurs at \((9,CCC)\). Across all 168 outputs one checks that each row and column is a permutation, that cell \((0,0)\) contains zero and that the 4809 rectangles are disjoint within each square, avoid that cell and have the specified pairs of symbols. Only these checks are needed for the witnesses.

Start \(z=1\) once per input, continuing across retries. Each call \(R(b)\) first sets \(z=16807z\bmod2147483647\), then returns \(z\bmod b\), even for \(b=1\). To shuffle a list, for \(i\) from its last index down to one swap positions \(i,R(i+1)\). Use zero-based indices and stable sorts throughout.

\textbf{Step 1.} Start each trial with empty slots numbered in increasing order, one per edge. For each of the three graphs in turn, shuffle its edge list, then sort by decreasing lexicographic key (contains zero, number of edges it meets). Place each edge in order into the free slot of index \(R(b)\) among the \(b\) allowed free slots in increasing order. A slot is forbidden if the edge contains zero and an earlier graph used zero there, or if the edge meets an edge already placed in another slot and some earlier graph used intersecting edges in those two slots. If no slot is allowed, retry this graph in the same order from scratch. Allow ten attempts including the first. Failure restarts the whole trial.

\textbf{Step 2.} Set entry \((0,0)\) to zero. In slot order draw \(f=R(2)\) once per slot. Put symbol number \(i+j+f\bmod2\) of its pair at row number \(i\) and column number \(j\) of their pairs using the endpoint order given above. Shuffle the increasing row list, then sort by increasing number of blanks.

\textbf{Step 3.} Process rows in that order. For each blank column \(j\) in increasing order shuffle the increasing list \(L_j\) of symbols still absent from both this row and that column, counting all prescriptions. Start a fresh empty map from symbols to columns. Visit the blank columns by increasing list length, breaking ties by column number. For each column call \(F(j)\) with a fresh empty set of seen symbols shared by recursive calls. Failure restarts the trial. Fill the row by the resulting map.

To evaluate \(F(j)\), give \(j\) the first unassigned symbol of \(L_j\) and succeed if one exists. Otherwise scan \(L_j\) in order. For each unseen symbol mark it seen and call \(F\) on its current owner. On the first success reassign the symbol to \(j\) and succeed. If none succeeds, fail.

\textbf{Extending a square.} For every \(n\ge51\) write

\[                n=m+6t,\quad 9\le m\le20,
                \quad t\ge7\text{ odd}.\]

Exactly one such \(m\) occurs in twelve consecutive integers. Take the indicated triple on \(m\) labels and attach \(t\) paths of length six at vertex zero in each graph, with separate new labels. Each tree retains its imbalance, each cycle retains its parity, and isolated vertices stay isolated.

For each new group of six labels together with zero use the following Latin square. Its six switches are given by the starting indices of consecutive pairs in the three coordinates.

\[\begin{array}{c|ccc}
 \text{row entries}&\text{row}&\text{column}&\text{symbol}\\
 0412356&0&2&1\\
 5021634&1&5&3\\
 1560243&2&1&5\\
 4653102&3&4&0\\
 2346015&4&0&2\\
 3205461&5&3&4\\
 6134520&&&
\end{array}\]

The switch lists are independent of the rows printed alongside. Each coordinate gives the path from zero to six. The corner \((0,0,0)\) is untouched.

It remains to combine the small squares. Between distinct new groups \(i,j\) modulo \(t\) put a six by six square with symbols from group \((i+j)/2\). Use the following square and its four disjoint transversals, indicated by column lists.

\[\begin{array}{c|c}
 \text{rows}&\text{transversals}\\
 512340&025413\\
 153402&140352\\
 235014&213504\\
 340521&401235\\
 401253&\\
 024135&
\end{array}\]

For each nonzero offset \(j-i\) and each transversal, take the union of its copies over all blocks of that offset. These \(4(t-1)\) disjoint sets each meet every new row, column and symbol once. Assign a different set to each of the \(m-1\) old nonzero labels. For a set assigned to \(w\), replace the symbol \(z\) at each of its cells \((x,y)\) by \(w\), putting \(z\) into \((x,w)\) and \((w,y)\). These are precisely the empty rectangles. Each new row and column recovers its lost symbols and gains all old nonzero labels. Each old nonzero row and column gains every new symbol once. Row and column zero were complete already. Thus all switches survive together.

\textbf{From three coordinates to many.} Read each square as a binary operation and combine inputs successively. Each input can be recovered from the output and all other inputs by inverting the operations. On the prescribed pairs each operation adds local bits up to a constant. The shared graph at an intermediate output is identical to that at the next input. Permute the next square\textquotesingle s slots to match the previous order. Thus each final box contains one parity class. The boxes are disjoint already on the first two inputs. Indeed two switchable boxes sharing a row and column would both have to contain the unique selected triple there.

This gives lists consisting entirely of \(C\), entirely of \(P\) or entirely of \(T\). For one \(T\) and all remaining graphs \(U\), start with \(TUU\) and continue with \(UUU\).

\textbf{Binary line sums.} For \(1\le\lambda\le n/2\) add \(\lambda-1\) copies of the unswitched operation with output labels permuted. Choose pointwise disjoint permutations avoiding both the identity and the edges of the output graph. Then each input in a box avoids both of its possible outputs in every added copy. For larger \(\lambda<n\) complement the array of line sum \(n-\lambda\).

Here is the existence check. Each label on either side forbids at most \(f=4\) partners for \(n\le50\), and at most \(f=4+t\le n/4\) otherwise. It suffices to find a regular bipartite subgraph of degree \(h=\lfloor n/2\rfloor-1\), then use its perfect matchings. Give allowed edges unit capacity, edges from a source to left vertices and from right vertices to a sink capacity \(h\). For sets of sizes \(a\ge b\) on opposite sides with \(a+b>n\), the cut condition is at least \(h(a+b-n)\) edges between them. There are at least \(b(a-f)\). If \(a-f<h\) the difference is smallest at \(b=a\), giving at least \(hn-(h+f/2)^2\ge0\) by the stated bounds. Otherwise the condition is immediate. Integral max-flow proves the assertion.

For any positive line sum without the binary restriction, simply add a fixed sum of \(\lambda-1\) Latin arrays to the first layer.

\section{Reading the divisors from switches}\label{sec:6}

For a family with \(r\) switches take the alternating sum over subsets \(S\) with sign \((-1)^{r-|S|}\). The gcd divides this mixed difference. For a polynomial of degree at most \(r\) it extracts the coefficient using every direction once. In the calculations below the order of edges in each list only matters up to sign.

\textbf{Tree calculations.} Assign tree edges injectively to incident vertices. Given the unused root, each edge must take its child, by stripping leaves. The product of the assigned difference entries changes sign when the root moves one step. With one extra column \(u\) the permanent is therefore, up to sign, the imbalance of the two parts. With \(e\) it is a unit. The determinant with \(u\) has magnitude the number of vertices, since moving the root also reverses the permutation sign. For an even cycle with trees attached all vertices must be used. The two cyclic directions have equal weight, giving permanent of magnitude two and determinant zero.

\textbf{Signed sharpness.} Take \(n-1\) switches. The first row of (3) applies with arbitrary edge differences. Use spanning trees in the signed coordinates and trees of imbalance \(p\) in the others. This gives the first coefficient gcd \(|\lambda|n^{s-1}p^m\).

For \(n-2\) switches we may replace the starting array by \(\lambda B\) modulo that first gcd. Indeed the degree-\((n-1)\) part in the integral variables is coefficientwise divisible by it. The mixed difference of the remaining polynomial is independent of the starting point. Use the second row of (3). In each coordinate take a tree on \(n-1\) vertices containing zero and leave one vertex isolated. In a signed coordinate the columns \(u,v\) give magnitude \(n\) by subtracting \(u\) from \(v\) and rooting at zero. In an unsigned one they give \(\pm(2b'-n)\), where \(b'\) is the size of the part containing zero minus the size of the other part. Indeed the isolated vertex can take either constant column in the \(u,u\) term and must take \(u\) in the \(u,e\) term. By relabeling after composition choose the part containing zero independently. Thus \(b'=\pm1\) for even \(n\) and \(b'=\pm2\) for odd \(n\). The gcd is \(q\) in either case. Independent choices thus recover the second coefficient gcd modulo the first.

\textbf{Ordinary sharpness.} With \(n\) slots take an even cycle with trees attached in every coordinate. The mixed difference has magnitude \(2^D\). For odd \(n\) take \(n-1\) spanning tree edges in each coordinate. As in the odd-side proof, modulo \(2^D\) only one constant column matters. Each imbalance is one, giving \(\pm\lambda/n\).

For even \(n\) and even \(\lambda\) use spanning trees in (5). The mixed difference of the matching sum there is odd. Indeed modulo two it is the product of the reduced incidence determinants of the trees, deleting vertex zero. Each is a unit by rooting. For odd \(\lambda\) and \(c=1\) take \(n-2\) edges of a tree avoiding zero in every coordinate. The mixed difference of \(b\) is odd by the same root count on \(n-1\) vertices, now summing over an odd number of roots.

For odd \(\lambda\) and \(c=0\) take \(n-1\) slots. Use a spanning tree in the first coordinate. In every other coordinate take an even cycle with trees attached on \(n-1\) vertices including zero, leaving one isolated vertex. The difference of (5) vanishes modulo \(2^D\) since the reduced incidence determinant vanishes there. With one \(B\) slot, only \(B_{\{1\}}\) survives. In each later coordinate the isolated vertex needs the column \(u\). This gives \(\pm\lambda 2^{D-1}\) and proves sharpness.

\section{Orders seven and eight}\label{sec:7}

For \(n=7,8\) and \(D\ge3\) the integer gcds remain sharp on nonnegative arrays for every \(\lambda\ge1\), and on binary arrays for every \(1\le\lambda<n\). We give the small squares explicitly. The ordinary permanent needs an extra argument because a family of \(n\) disjoint switches may be unavailable.

\textbf{Switches in the small squares.}

Read each string as a row. In the lists of switches, \(ab\) means the pair of labels \(a,b\). Each triple gives a row pair, a column pair and a symbol pair. One can check directly that the rows and columns are permutations, the indicated rectangles are disjoint and each contains just its two prescribed symbols. Write \(L\) for the spanning path in label order.

\[\begin{gathered}
\text{7  LLL} \\
\text{0412356}\quad \text{5021634}\quad \text{1560243}\quad \text{4653102} \\
\text{2346015}\quad \text{3205461}\quad \text{6134520} \\
\text{01-23-12}\quad \text{12-56-34}\quad \text{23-12-56}\quad \text{34-45-01} \\
\text{45-01-23}\quad \text{56-34-45}
\end{gathered}\]

\[\begin{gathered}
\text{8  LLL} \\
\text{06712453}\quad \text{43621705}\quad \text{34276510}\quad \text{71035642} \\
\text{50167234}\quad \text{67540321}\quad \text{12453067}\quad \text{25304176} \\
\text{01-34-12}\quad \text{12-01-34}\quad \text{23-45-56}\quad \text{34-12-01} \\
\text{45-56-23}\quad \text{56-23-45}\quad \text{67-67-67}
\end{gathered}\]

\[\begin{gathered}
\text{8  LLV} \\
\text{21350476}\quad \text{12734560}\quad \text{75643012}\quad \text{46521703} \\
\text{03267145}\quad \text{37012654}\quad \text{54106327}\quad \text{60475231} \\
\text{01-01-12}\quad \text{12-34-34}\quad \text{23-12-56}\quad \text{34-45-17} \\
\text{45-67-45}\quad \text{56-23-01}\quad \text{67-56-23}
\end{gathered}\]

\[\begin{gathered}
\text{7  XXX} \\
\text{4320651}\quad \text{0134562}\quad \text{1063425}\quad \text{6215034} \\
\text{5602143}\quad \text{3451206}\quad \text{2546310} \\
\text{01-45-56}\quad \text{12-01-01}\quad \text{34-56-34}\quad \text{45-34-12} \\
\text{56-12-45}
\end{gathered}\]

\[\begin{gathered}
\text{7  XXY} \\
\text{0534216}\quad \text{4365120}\quad \text{3420561}\quad \text{2641035} \\
\text{6012453}\quad \text{5106342}\quad \text{1253604} \\
\text{01-45-12}\quad \text{12-01-34}\quad \text{34-56-35}\quad \text{45-12-01} \\
\text{56-34-36}
\end{gathered}\]

Here \(V\) is the path through \(0,\ldots,6\) with edge \(17\) added. The forest \(X\) consists of paths \(012\) and \(3456\). The forest \(Y\) replaces the latter path by a star centered at \(3\). Omitting the last switch of the order-eight \(LLL\) square gives the path through \(0,\ldots,6\) in all three lists.

Compose squares as before. In the signed case put two signed coordinates at the ends of the chain and use their graph type also at all intermediate outputs. Thus at most one graph in a triple needs a different type. We can permute the three roles of a Latin square, since any two coordinates determine the third. Align each incoming list with the preceding output list by reordering slots.

For nonnegative arrays we may add any fixed \(\lambda-1\) Latin hypercubes. For binary arrays write \(l=\min(\lambda,n-\lambda)\). Start with the composed hypercube and add \(l-1\) copies shifting the final output by distinct offsets in \(\{2,\ldots,n-2\}\) modulo \(n\). The final output graph always has consecutive pairs, so these copies are disjoint and avoid both choices on every box. Keep them fixed when switching the boxes. Complement the array if \(\lambda>n/2\).

\textbf{Signed sums.}

Use \(n-1\) switches with spanning paths in signed coordinates. In unsigned coordinates use \(L\) for seven and \(V\) for eight. The imbalances have magnitudes one and two respectively, giving the first coefficient gcd as before.

For \(n=8\) use six switches on the path through \(0,\ldots,6\) in every coordinate. The unsigned factor of the second coefficient has magnitude \(|2-8|=6\). This suffices since \(\gcd(8\cdot2^m,\lambda 6^m)=2^m\gcd(8,\lambda)\), where \(m=D-s\).

For \(n=7\) take five switches with \(X\) in signed coordinates and \(Y\) elsewhere. In a signed coordinate the determinant with \(u,v\) has magnitude \(7\cdot4\). Indeed replace \(v\) by \(-7e\) after subtracting \(u\). This roots the first component at zero, leaving four choices for the other root with equal determinant sign. In an unsigned coordinate reduce modulo seven, so that \(v=u\). The two orders of assigning the constant columns to the components give twice the product of their imbalances, of magnitude four. Thus after removing \(|\lambda|7^{s-2}\) the first coefficient gives seven and the second gives \(\lambda\) times a unit modulo seven. This proves the required gcd.

\textbf{One fewer switch for the permanent.}

Use \(LLL\) throughout. In each coordinate put \(\epsilon(i)=(-1)^i\) and orient each path edge difference \(h\) to have entries \(\epsilon(i)\) at its two endpoints and zero elsewhere. For slot \(j\) write \(H_j\) for the tensor of these differences and \(\sigma_j H_j\) for the actual switch from the initial array \(A\), with \(\sigma_j=\pm1\). Multiply the mixed difference on all \(n-1\) boxes by \((\prod_y\epsilon(y))^D\prod_j\sigma_j\). The result is

\[ F(A)=\sum_x A(x)\prod_{i=1}^D\epsilon(x_i)
             +2^{D-1}\sum_j\sigma_j .\]

Indeed, a term using each direction once leaves one slot of \(A\). In a coordinate with root \(x_i\) all other vertices occur once, contributing \(\epsilon(x_i)\prod_y\epsilon(y)\). A term with a duplicated direction has two assignments per coordinate, both using all vertices, and a multiplicity denominator of two. The common sign cancels with the normalizing factor.

For seven the odd-side calculation modulo \(2^D\) gives \(F(A)\equiv\pm\lambda/7\), since the spanning paths have imbalance one. For eight the first sum vanishes modulo \(2^D\). Indeed expand \(\epsilon=1-2\mathbf1_{\rm odd}\). A term choosing \(j<D\) odd-label restrictions gives \((-2)^j4^j\lambda 8^{D-j-1}\) by the line sums, and the last term already contains \(2^D\). The seven signs in the second sum therefore give exact valuation \(D-1\). When the smaller divisor \(2^{D-2}\) is required, the six-switch paths omitting label seven give odd mixed difference of \(b\), by using that label as the forbidden one.

It remains to exclude extra prime factors. First suppose \(D\ge4\). In each of the \(D-2\) composing squares select one prescribed rectangle. At each junction choose the next rectangle so that its input edge is adjacent to, and different from, the preceding output edge in the common path. Toggle each selected rectangle independently in its own square and recompose before taking \(F\). All pair lists are preserved. The sign \(\sigma_j\) depends only on the orientations in slot \(j\) along the chain, since the local bits add up to a constant at each step. The chosen slots are not all the same. Consequently the mixed difference over these new toggles kills every \(\sigma_j\).

For the first sum, a composing square \(z=f(x,y)\) acts by the matrix \(M_{zx}=\epsilon(y)\), using the unique \(y\) giving \(z\). For the composed hypercube this sum is

\[ \epsilon^\top M_{D-2}\cdots M_1\epsilon .\]

Toggling one rectangle changes its matrix by \(\pm2 h_{\rm out}h_{\rm in}^\top\), since the two labels in the other input pair have opposite signs. The mixed difference takes the product of these changes. Each adjacent edge pairing is one and the end pairings with \(\epsilon\) are two. We obtain magnitude \(2^D\), unchanged by adding a fixed background.

For binary arrays each added copy is recomputed after the internal toggles, still held fixed for the final box switches. The leftmost \(\epsilon\) is replaced by the sum of its translates by the chosen offsets including zero. Choose the final toggle first, with output pair \(01\), and work backwards along adjacent edges. Use the first \(l-1\) offsets of \(2,3,4\). The end pairing is then two or four, since no translated endpoint wraps. Complementation just negates this mixed difference. Thus the new difference is still a power of two. For seven the already determined valuation of \(\lambda\) is less than \(D\) in the binary range, so this suffices.

Finally let \(D=3\). For nonnegative arrays with \(\lambda\ge2\), vary one added Latin square by a single switch on consecutive pairs in all coordinates. Such a square can be obtained from \(LLL\) by relabeling. The change of \(F\) has magnitude eight, since the original box directions stay fixed and each end pairing is two.

For the binary case with \(l\ge2\), use either offset two or offset three for one added copy, keeping all other offsets fixed and distinct from these two. The correction in \(F\) is unchanged. In the two \(LLL\) squares the vectors \(M_1\epsilon\) are

\[ (3,-1,-1,3,-5,-1,3),\quad (-4,4,0,4,-4,0,0,0).\]

Pairing them with \(\epsilon(i+2)-\epsilon(i+3)\), with arguments reduced modulo \(n\), gives \(-8\) and \(-32\). These again exclude all odd primes.

For line sum one, the two \(LLL\) squares give \(F=-1,-20\) respectively. Indeed the first sums are \(-1,-16\) and the sums of the switch signs are \(0,-1\). The sign in a rectangle is \(-\epsilon(x)\epsilon(y)\epsilon(z)\) for any of its occupied triples. A second order-eight \(LLL\) square gives \(F=40-4=36\).

\[\begin{gathered}
\text{05432167}\quad \text{10346572}\quad \text{41275603}\quad \text{32167045} \\
\text{23610754}\quad \text{54701326}\quad \text{67054231}\quad \text{76523410} \\
\text{01-23-34}\quad \text{12-45-56}\quad \text{23-12-12}\quad \text{34-67-45} \\
\text{45-34-01}\quad \text{56-56-23}\quad \text{67-01-67}
\end{gathered}\]

Complementation replaces \(F\) by \((\sum_i\epsilon(i))^3-F\), giving \(2\) for seven and \(20,-36\) for eight. In each case these differences have no common odd prime. Together with the six-switch test when required, this proves sharpness.

\section{The exceptional Latin squares}\label{sec:8}

\begin{namedproof}{Theorem}{positive}{Proof}

The switch construction proves sharpness from order nine, and the separate calculations give orders seven and eight. Specializing the two integer formulas gives the last three columns. It remains to check the Latin square table for \(2\le n\le6\). Normalize the first row and column to increasing order by permuting labels. This preserves counts and absolute signed counts. We record the complete finite calculation so that the small exceptions can be checked without a database.

\[\begin{array}{c|r|l}
 n&\text{reduced squares}& (T,|T_{\{1,2\}}|)\\ \hline
 2&1&(0,0)\\
 3&1&(3,3)\\
 4&4&(0,0),(8,8)\\
 5&56&(3,3),(15,5)\\
 6&9408&(0,0),(8,0),(8,8),(24,24),(32,0)
\end{array}\]

Starting with row zero, append in position \(i\) every permutation beginning with \(i\) that avoids all earlier entries in its column at every position. Recurse until \(n\) rows have been chosen. This visits each reduced square once. For each column permutation \(\pi\) test whether the entries at \((i,\pi(i))\) are distinct. If so add one to the first count and the sign of \(\pi\) to the second before taking the absolute value. Taking the two gcds in each row finishes the proof.\end{namedproof}

\section{Transferring arithmetic to nonnegative arrays}\label{sec:9}

There is a general reason why negative entries stop mattering. Suppose \(n=2\) or \(n\ge4\). Let \(Q\) be any polynomial of total degree at most \(k\) taking integer values on the lattice of arrays with common line sum \(\lambda\ge k\). The gcd of its values is unchanged if one considers only sums of \(\lambda\) Latin arrays.

Indeed each basis direction \(H_\alpha\) is a difference of two Latin arrays. For \(D=2\) switch a pair in a permutation matrix. For higher dimensions embed the two by two addition table modulo two into a Latin square of side \(n\). For \(n\ge4\) fill the top right rectangle by two cyclic shifts of the remaining symbols. Complete one row at a time by matching columns to missing symbols, possible since the bipartite graph is regular. Compose the operation and relabel the coordinates to realize the desired box.

Let \(g\) be the gcd on the restricted set. By descending induction on \(j\), every mixed difference of order \(j\) in basis directions, with repetitions allowed, belongs to \(g\mathbb Z\) everywhere. This is true above degree \(k\). For the induction step, the next differences show that the value modulo \(g\mathbb Z\) is independent of the base point, since the directions generate the lattice of differences. Evaluate at the sum of the initial arrays of the \(j\) switches in separate layers, padding with fixed layers. Every evaluation is then in the restricted set. Taking \(j=0\) proves the claim.

At \(n=3\) we can instead use \(\lambda\ge3k\) for nonnegative arrays. Start with every entry equal to \(\lfloor\lambda/3\rfloor\) and add the remainder at tuples whose labels sum to zero modulo three. Every entry is at least \(k\), so all mixed differences of orders at most \(k\) can be evaluated there. The same induction applies. In particular all full diagonal gcds hold on nonnegative arrays for every \(n,D\) when \(\lambda\ge\max(n,9)\).

\section{What signs can distinguish}\label{sec:10}

A matching has \(2^{D-1}\) possible sign patterns, regarding simultaneous reversal of all signs as immaterial. Write \(N_x\) for the total weight in class \(x\) and \(\chi_J(x)\) for the product on an even set \(J\).

\begin{statementblock}{Corollary}{classes}{Parity of sign classes}

For even \(n\) and odd \(D\) all classes have equal parity. For even \(n\) and even \(D\), classes with the same product of signs have equal parity. Classes of opposite products differ modulo two by \(\lambda^2 b\).

\end{statementblock}

\begin{namedproof}{Corollary}{classes}{Proof}

Normalize the first sign to be positive. The \(\chi_J\) are then the products of arbitrary subsets of the remaining signs, so

\[ N_x-N_y=2^{1-D}\sum_{J\text{ even}}
          (\chi_J(x)-\chi_J(y))T_J .\]

Indeed summing products of two characters over the subsets gives zero if the patterns differ, by toggling a differing coordinate, and \(2^{D-1}\) otherwise. The empty set drops out. Modulo two each differing character contributes \(T_J/2^{D-2}\). When \(a\) is even only pairs can contribute by (4). If the patterns differ on \(k\) coordinates there are \(k(D-k)\) such pairs with opposite characters. When \(a\) is odd only the full set can contribute, requiring even \(D\), and its character changes for odd \(k\). Both cases give the stated parities.\end{namedproof}

In three coordinates a Latin square has entry one at \((i,j,L(i,j))\) and zero elsewhere. Thus \(\lambda=1\) and (4) gives \(T\equiv T_J\equiv(2-n)b\pmod4\) for each pair. For \(D=4\), \(4\mid n\), \(n\ge8\) and Latin arrays, the ordinary gcd is eight, while the two-sign gcd is four. The divisibility conclusions alone cannot ensure a transversal.

\section{Partial matchings}\label{sec:11}

Let \(M_k\) be the total weight of all matchings of size \(k\), without signs. We have \(M_0=1\) and \(M_1=\lambda n^{D-1}\). For \(2\le k<n\) write \(G(k)\) for the nonnegative gcd of \(M_k\) over integer arrays of line sum \(\lambda\).

\begin{statementblock}{Theorem}{partial}{Partial matchings}

For even \(k\) we have \(G(k)=1\). If \(k,n\) are both odd then \(G(k)=\gcd(2^D,\lambda)\). For odd \(k\) and even \(n\) put

\[ \eta=\begin{cases}
  1 & n\equiv2\pmod4,\\
  1 & 4\mid n,\quad D\text{ odd},\quad k\equiv3\pmod4,\\
  0 & \text{otherwise}.
 \end{cases}\]

Then \(G(k)=2^{D-1}\) if \(\lambda\eta\) is odd and \(G(k)=2^D\) otherwise. All these gcds remain sharp for nonnegative integer arrays for \(\lambda\ge k\) if \(n\ge4\), and \(\lambda\ge6\) for \(n=3\).

\end{statementblock}

\begin{namedproof}{Theorem}{partial}{Proof}

Use the integral expansion \(A=\lambda B+Z\) in (1). We now have \(k\) slots, with injective assignments in each coordinate. Divide by the same multiplicity factorials as before.

Always \(G(k)\mid 2^D\). Take two unit forward differences in \(z_{(1,\ldots,1)}\) and one in each \(z_{(i,\ldots,i)}\) for \(2\le i\le k-1\). Only the degree-\(k\) term with these multiplicities survives. Its coefficient is \((-2)^D/2\) by (2), giving \((-2)^D\) after differencing. If \(k\) is even, instead difference once in each of \(k\) distinct diagonal variables. The result is \((1-k)^D\), which is odd.

Suppose \(k\) odd. First \(2^D\mid M_k(Z)\). Distinct tensor slots give an even factor in every coordinate by (2). A repeated tensor can contribute only when a matching of \(k-1\) nonzero tuples has one tuple duplicated. Each choice of duplicate gives coefficient \((-2)^D/2\). All \(k-1\) monomials agree modulo two since squaring fixes parity. Their sum is even.

Consider terms with exactly one \(B\) slot. Put \(a=n-k+1\) and \(x=a(2-k)\). In a coordinate with distinct indices on the \(k-1\) variable slots, a column \(e\) gives one and a column \(u\) gives \(x\) by (2), since \(a\) labels remain for that column. With one pair repeated these answers become zero and \(-2a\). Other repetitions vanish. For a monomial with \(t\) coordinates having one repeated pair and distinct indices elsewhere, the coefficient is

\[ \lambda(-2a)^t
 \sum_{j=1}^{D-t}\binom{D-t}{j}(-n)^{j-1}x^{D-t-j}.\]

Indeed the nonempty index set of \(B_I\) must avoid the \(t\) coordinates with a pair. A repeated tensor gives \(t=D\) and zero before division by its multiplicity factorial.

For \(t=0\) the coefficient is \(\lambda[x^D-(x-n)^D]/n\). It is attained modulo \(2^D\) by taking one difference in each of \(k-1\) distinct diagonal variables. Higher degree terms come from \(M_k(Z)\) and lower degrees disappear. If \(n\) is odd, \(x\) is odd, so the coefficient is \(\lambda\) times an odd integer. All terms using \(B\) together give a multiple of \(\lambda\) by integrality. This proves the odd-side formula.

Now let \(n\) be even. A term with \(r\ge2\) slots \(B_I\) vanishes unless their nonempty index sets are disjoint, since two columns \(e\) in a coordinate cannot both take zero. The \(B_I\) slots are therefore distinct. A repeated variable tensor gives zero in any coordinate containing \(e\), since its equal columns would both need the same nonzero label. Hence no multiplicity denominator remains. In every coordinate there is at least one column \(u\). If there are \(l\) such columns, assign all other columns first. The remaining count is

\[                 (n-k+1)(n-k+2)\cdots(n-k+l).\]

Its first factor is even, giving divisibility by \(2^D\).

Only the single \(B\) slot remains. Both \(a\) and \(x\) are even, so the coefficient above is divisible by \(2^{D-1+t}\). For \(t=0\) divide by \(2^{D-1}\) and put \(X=x/2\), \(b=n/2\). The result is

\[                   \lambda\frac{X^D-(X-b)^D}{b}.\]

For odd \(b\) the quotient is odd. For even \(b\) it is congruent to \(D X^{D-1}\) modulo two by the binomial expansion, and then \(X\) is odd exactly when \(k\equiv3\pmod4\). The diagonal differences above therefore give sharpness.

The transfer argument proves the nonnegative assertion.\end{namedproof}

\section*{Contributions and review}
The author directed the research. OpenAI coding agents developed
the proofs, compared them with prior work and wrote the exposition.
Separate agents checked the proofs and independently replayed
the finite construction. The paper has not received external peer
review or formal verification.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}